\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\topskip42\p@}{\topskip26\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@23\p@}{}{}
\makeatother
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Three Errors in Erd\H{o}s and Hajnal\textquoteright s Proofs on Chromatic Numbers of Graphs and Hypergraphs},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Chromatic number, hypergraph, girth, Moore bound, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\EH}{Erd\H{o}s and Hajnal}
\newcommand{\col}{\operatorname{Col}^{*}}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\title[Three Errors in Erd\H{o}s and Hajnal's Proofs]{Three Errors in Erd\H{o}s and Hajnal's Proofs\\on Chromatic Numbers of Graphs and Hypergraphs}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026. \quad DOI \href{https://doi.org/10.5281/zenodo.25736479}{10.5281/zenodo.25736479}}
\edef\zipfile{\detokenize{Three_Errors_in_Erdos_and_Hajnals_Proofs_on_Chromatic_Numbers_of_Graphs_and_Hypergraphs.zip}}
\IfFileExists{\zipfile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\zipfile} >>} file {\zipfile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\zipfile) /Desc (Lean sources, verification logs and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\zipfile) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The archive is also embedded in this PDF.}%
}{\newcommand{\leanarchive}{The archive accompanies this paper.}}
\begin{document}
\begin{abstract}
In 1966, \EH{} claimed that in a set-system without short circuits, neighbourhoods must grow at a prescribed rate for as many steps as the circuit restriction allows. We disprove this estimate even for regular graphs. At a fixed logarithmic scale it requires at least $15{,}625$ vertices in a graph of order $13{,}680$, and more than $n^{5/4}/25$ vertices in arbitrarily large graphs of order $n$. We also disprove the inference that a lower bound on the quasi-colouring number forces a large fan at every vertex. A third error, probably a slip, occurs in the expected number of bad sets. For $4$-uniform systems with circuitlessness parameter two, the ratio of the expectation to the printed upper bound tends to seven. We give corrected proofs of both theorems. Lean~4 verifies all the counterexamples, including the graph of order $13{,}680$, and both repairs.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{The growth estimate}

Let $H$ be a family of distinct $k$-subsets of a set $S$ of $n$ vertices, $k\ge2$.
Following \cite[Definition 13.2]{EH}, call $H$ \emph{$s$-circuitless} if
\begin{equation}\label{sparse}
 \left|\bigcup F\right|\ge 1+(k-1)|F|
 \qquad(\varnothing\ne F\subseteq H,\ |F|\le s).
\end{equation}
Throughout, $s$ is an integer and $\log$ is natural. For graphs this means girth greater than $s$. A cycle violates \eqref{sparse}, and every nonempty forest has more vertices than edges.

A \emph{fan} at $x$ is a family of edges through $x$ any two of which meet only at $x$. In a vertex order, an edge is completed at its last vertex. The quasi-colouring number $\col(H)$ is the least integer $b$ for which some order has, at every $x$, fewer than $b$ edges in every fan completed at $x$ \cite[Definition 13.7]{EH}. The strict inequality matters.

Theorem 13.6 of \cite{EH} asserts that if $s\ge c\log n$ for fixed $c>0$, then the chromatic number is bounded in terms of $c$. A proper colouring permits no monochromatic edge. In the proof outline on p.~98 the authors assume $\col(H)\ge m$, take a fan of size at least $m$ at every vertex and expand from an arbitrary vertex. They write $V(0)$ for the root together with its fan's vertices and form $V(i+1)$ by adjoining the vertices of the fans at all points of $V(i)$. Their final display in this proof is
\begin{equation}\label{printed}
 n\ge |V([c\log n])|\ge \big((m-1)(k-1)\big)^{[c\log n]-1}.
\end{equation}
Here $r=[c\log n]=\lfloor c\log n\rfloor$. Even when all the fans exist, the last term can exceed $n$.

\begin{theorem}\label{fail}
For graphs and for triple systems, \eqref{printed} can fail with $s=r=3$. Moreover, with $c=5/(4\log 5)$ there are arbitrarily large $6$-regular graphs satisfying \eqref{sparse} for $s=r+1$ in which the right side of \eqref{printed} for $m=6$ is
\[
 5^{r-1}>n^{5/4}/25.
\]
In particular the ratio of that side to $n$ is unbounded.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{fail}, finite examples]
Take $c=3/\log n$ separately in each example. In $K_{4,4}$ all four incident edges at each vertex form a fan. Every order completes four edges at its last vertex, so $\col=5$. There is no triangle. Setting $m=4$ gives $8\ge 3^2$. Already at distance two, the four branches from a root reach the same three vertices.

For the second example use the classical generalized quadrangle of order two \cite{Brouwer}. The vertices are the fifteen pairs from a six-set. An edge is a partition of that set into three pairs. Every vertex has degree three, and two edges meet in at most one vertex. Three edges could have union of size less than seven only if they met pairwise at three distinct vertices. Those three pairs would be pairwise disjoint. Any two determine the entire partition, a contradiction. Thus \eqref{sparse} holds. The last vertex of any order completes a fan of size three. With $m=k=3$, \eqref{printed} reads $15\ge 4^2$.
\end{proof}

\section{The degree inference and the corrected growth bound}

\begin{proposition}\label{core}
The assumption $\col(H)\ge m$ need not give a fan of size $m$ at every vertex. In fact even a fan of size $m-1$ can fail there. What follows, for $m\ge2$, is the existence of a nonempty induced subsystem of minimum degree at least $m-1$.
\end{proposition}
\begin{proof}
Take $m=5$ in $K_{4,4}$. All degrees are four. Now add a pendant edge at an old vertex. In every order the last of the eight old vertices still completes four old edges. The new vertex has degree one. Both graphs are $3$-circuitless.

For the positive assertion, repeatedly remove a vertex of current degree less than $m-1$, discarding its incident edges. If this empties the system, the reverse removal order completes at most $m-2$ edges at each vertex. This contradicts $\col(H)\ge m$. When $s\ge2$, \eqref{sparse} ensures that the incident edges themselves form a fan.
\end{proof}

The next estimate is a weak form of the Moore bound. For the regular hypergraph version and its relation to the bipartite bound see Ellis and Linial \cite[Lemma~1]{EL}. We give a proof using \eqref{sparse} directly.

\begin{lemma}\label{growth}
Let $d,i$ be nonnegative integers with $2i\le s$. If a nonempty $s$-circuitless $k$-uniform system has minimum degree at least $d+1$, then
\begin{equation}\label{true}
 n\ge \big(d(k-1)\big)^i.
\end{equation}
\end{lemma}
\begin{proof}
At level zero use a single root. At each level give each vertex $x$ a parent edge $p_x$, using the empty set at the root. For any two vertices $x,y$ at level $i$, maintain a family $F$ of at most $2i$ edges and a set $T$ containing their union and $x,y$, with
\[
 |T|\le1+(k-1)|F|.
\]
Only $p_x$ can occur in $F$ through $x$, and likewise for $y$. For equal vertices we may always use $F=\varnothing$, $T=\{x\}$.

If $e\notin F$ meets $T$ at $x$ and $|F|<s$, then $e\cap T=\{x\}$. Indeed, adding $e$ must increase the size of $T$ by at least $k-1$ by \eqref{sparse}. Enlarging $F,T$ this way preserves the size inequality.

Whenever $2i+2\le s$, extend from each $x$ along all edges $e\ne p_x$ through $x$, taking every other point of $e$ as a child. Compare two choices $(x,e)$ and $(y,f)$ using the family just described. Both edges are outside $F$. If $e=f$, then $x=y$. Otherwise add $e$ and then $f$. The latter meets $T\cup e$ only at $y$, so no two distinct choices give the same child. The enlarged family and set work for the two children, with parents $e,f$. For two children of the same edge one addition suffices. Thus each level multiplies the count by at least $d(k-1)$.
\end{proof}

\begin{proposition}\label{colour}
Let $H$ be an $s$-circuitless $k$-uniform system on $n$ vertices. If $b\ge1$ is an integer and $n<b^s$, then $\chi(H)\le b^3+1$ and $H$ has an independent set of size at least $\lfloor n/(b^3+1)\rfloor$.
\end{proposition}
\begin{proof}
For $s<2$ we have $n\le b$, so use distinct colours. Otherwise put $i=\lfloor s/2\rfloor$, so $3i\ge s$. Every nonempty induced subsystem contains a vertex of degree at most $b^3$, since otherwise \eqref{true} would give $n\ge b^{3i}\ge b^s$. Colour in reverse removal order. Each edge being completed forbids at most one colour. A largest colour class gives the independent set. For $s\ge c\log n$ and $n>1$ choose any integer $b>\exp(1/c)$, which gives Theorem 13.6. The single-vertex case is immediate.
\end{proof}

\section{An infinite family at one fixed logarithmic scale}

The bipartite $6$-regular graphs of Lubotzky, Phillips and Sarnak \cite[\S\S2--3, Theorem~3.4]{LPS} already contradict \eqref{printed}. Their girth is at least $\frac43\log_5 n-O(1)$, which exceeds $\frac54\log_5 n+1$ for large $n$. To give a self-contained proof and a concrete example, we use their norm-five generators on two norm classes of finite quaternions.

\begin{proof}[Proof of Theorem~\ref{fail}, infinite family]
For a prime $p>16$, work with Hamilton quaternions over $\F_p$. Write $\bar x$ for conjugation and $Q(x)=x\bar x$ for the sum of the four coordinate squares. The vertices are the quaternions of norm $1$ or $5$, including the identity. For each of the six labels
\[
 a\in\{1\pm2\mathbf i,\ 1\pm2\mathbf j,\ 1\pm2\mathbf k\}
\]
join each norm-one $x$ to $xa$. The reverse operation sends $y$ to $y\bar a/5$. Multiplicativity of the norm makes these inverse matchings. The labels are distinct modulo $p$ and every vertex is invertible, so the graph is simple and $6$-regular. Fixing three coordinates leaves at most two choices for the fourth for each norm. Hence $n\le4p^3$.

A closed walk without immediate reversals has even length $2h>0$. Form its integral product $z$ by multiplying the successive labels, conjugating at steps from norm five. Then
\begin{equation}\label{lps}
 Q(z)=5^{2h},\qquad z\equiv 5^h\pmod p.
\end{equation}
The second equality follows by cancelling the starting vertex and clearing the $h$ denominators.

We check that $z$ is nonreal. Modulo $5$, each nonempty partial product is nonzero and annihilates on its right the reverse of the last factor. This holds for the first factor since its real coordinate is $1$ and its norm is $5$. If the next factor also gave zero, the partial product would annihilate the difference of two distinct available factors. That difference has norm $8$ or $16$, hence is invertible modulo $5$. This proves the induction. A nonzero scalar modulo $5$ cannot annihilate the reverse factor.

Write $z_0$ for the real coordinate. Thus $|z_0|<5^h$. By \eqref{lps}, $p^2$ divides $(5^h-z_0)(5^h+z_0)$, the sum of the three remaining squares. The second factor is nonzero modulo $p$. Consequently $p^2\le 5^h-z_0\le 2\cdot5^h$, giving
\begin{equation}\label{cycle}
 p^4\le 4\cdot 5^{2h}.
\end{equation}
Put $r=\lfloor\frac54\log_5 n\rfloor$. For $p>4^9\cdot 5^4$,
\[
 (4\cdot5^{r+1})^4\le4^4\cdot 5^4 n^5
 \le 4^9\cdot 5^4 p^{15}<p^{16}.
\]
By \eqref{cycle} the graph is $(r+1)$-circuitless. Its order grows without bound, since for each fixed $u$ sufficiently large $p$ excludes all cycles of length at most $2u$ and Lemma~\ref{growth} gives $n\ge5^u$. Every last vertex completes six edges. Taking $m=6$ now gives the claimed failure since $r>\frac54\log_5 n-1$.
\end{proof}

\newpage
\subsection*{A counterexample at \texorpdfstring{$p=19$}{p = 19}}

The graph just constructed has $13{,}680$ vertices and girth ten when $p=19$. To count the vertices, let $f(t)$ count the ordered pairs $(a,b)\in\F_{19}^2$ with $a^2+b^2=t$. The squares of $0,1,\ldots,9$ modulo $19$ are
\[
 0,1,4,9,16,6,17,11,7,5.
\]
The residue $0$ has one square root and the other nine residues have two each. Counting ordered sums of these squares with multiplicities gives $f(0)=1$ and $f(t)=20$ for $t\ne0$. Thus each nonzero norm $u$ occurs $\sum_t f(t)f(u-t)=2\cdot20+17\cdot20^2=6{,}840$ times.

Every factor of $z$ has real part $1$ and even imaginary coordinates. Multiplication preserves even imaginary coordinates and real part $1$ modulo $4$. Thus $4\mid 5^h-z_0$. Since $19^2$ also divides this positive difference, a cycle with $2h\le8$ would give
\[
 1{,}444=4\cdot19^2\le 5^h-z_0\le2\cdot5^4=1{,}250.
\]
For a cycle of length ten, write $(a,b)$ for $a+b\mathbf i$ and use the following two rows with indices modulo five.
\[
 \begin{array}{c|ccccc}
 j&0&1&2&3&4\\ \hline
 x_j&(1,0)&(7,3)&(2,4)&(2,15)&(7,16)\\
 y_j&(1,17)&(13,8)&(10,0)&(13,11)&(1,2)
 \end{array}
\]
The ten points are distinct, $Q(x_j)=1$ and $y_j=x_j(1-2\mathbf i)=x_{j+1}(1+2\mathbf i)$. Thus each $y_j$ joins $x_j$ to $x_{j+1}$. Now $5^{28}\le 13{,}680^5<5^{32}$, so $r=7$ for the fixed $c$ in Theorem~\ref{fail}. Even with $s=9$, \eqref{printed} would require $13{,}680\ge 5^6=15{,}625$.

\section{The expected number of bad sets}

Theorem 13.3 of \cite[p.~95]{EH} asserts that for each $k\ge3$ and $s\ge1$ there is an $\varepsilon>0$ such that, for every sufficiently large $n$, some $s$-circuitless $k$-uniform system on $n$ vertices has no independent set larger than $n^{1-\varepsilon}$.

In the proof of Theorem 13.3, \EH{} choose $N$ distinct $k$-edges uniformly from the $A=\binom nk$ possible edges. Fix $2\le t\le s$, put $w=(k-1)t$, and let $Z_t$ count the $w$-subsets $X$ containing at least $t$ chosen edges. The variable of \cite[pp.~96--97]{EH} is $Z=\sum_t Z_t$. Distinct $t$ give different sizes and $t=1$ contributes nothing. In this section $t\le N\le A$ and $w\le n$. Write $D=\binom wk$.

The $t$-summand in their proposed upper bound for $\E Z$ in \cite[equation (7)]{EH} is
\[
 B_t=\binom nw\binom wt\binom A{N-t}\bigg/\binom AN.
\]
The same choice factor appears in the sentence that begins at the foot of p.~96. The choices are sets of edges inside $X$. Their number is $\binom Dt$. The omission is probably a slip. Later on p.~97 the authors themselves use $\binom{(k-1)s}{k}$ to bound the number of edges inside such a set. Nevertheless, (7) is false as printed. Since the last binomial in the numerator also overcounts, a comparison of choice factors alone would not disprove the inequality.

\begin{theorem}\label{count}
For $k=4$, $s=2$ and $N=\lfloor n^{5/4}\rfloor$, equation (7) of \cite{EH} fails for all sufficiently large $n$. More precisely,
\[
 \lim_{n\to\infty}\frac{\E Z}{B_2}=7.
\]
Already at $n=16$ the expectation exceeds $5B_2$.
\end{theorem}
\begin{proof}
For the lower bound count outcomes in which $X$ contains exactly $t$ chosen edges. For the upper bound mark $t$ of the chosen internal edges and allow all remaining choices outside the marked family. Thus
\begin{equation}\label{sand}
 \binom nw\binom Dt\binom{A-D}{N-t}
 \le \binom AN\E Z_t
 \le \binom nw\binom Dt\binom{A-t}{N-t}.
\end{equation}
Define $U_t$ by replacing $\binom wt$ with $\binom Dt$ in $B_t$. A uniform $(N-t)$-subset of the $A$ edges meets a specified set of $D$ edges with probability at most $D(N-t)/A$, by summing the inclusion probabilities. Hence
\begin{equation}\label{ratio}
 (1-D(N-t)/A)U_t\le \E Z_t\le U_t.
\end{equation}
The exponent $5/4=1+\eta$ has $0<\eta<1/s$, as required in \cite{EH}. Here $t=2$ is the only term, $w=6$, $D=15$ and $\binom{15}2/\binom62=7$. At $n=16$, $N=32$, $A=1820$ and $7(1-450/1820)>5$. More generally, for any integer $L\ge1$ and $n\ge5040L+48$, the error from seven is at most $1/L$, since $N\le n^2$ and $A\ge n^3/48$.
\end{proof}

The discrepancy is unbounded if the uniformity varies. Indeed, let $s=t=2$, $k\ge4$, $w=2k-2$. Then $D=\binom w{k-2}\ge\binom w2$ by monotonicity up to the middle. For $n\ge96D+2k+48$ and the same $N$, \eqref{ratio} gives
\[
 \frac{\E Z}{B_2}\ \ge\ \frac{\binom D2}{2\binom w2}
 \ \ge\ \frac{\binom w2-1}{4}.
\]
Here $\binom nk\ge\binom n3\ge n^3/48$. In Theorem 13.3 the parameters $k,s$ are fixed, so the corrected coefficient can still be absorbed in a constant.

\section{A quantitative repair of Theorem 13.3}

Bollob\'as and West \cite{BW} give an alternative proof by independent sampling and deletion of short cycles. We retain the fixed sample size of \cite{EH} and give an explicit threshold for every $k,s$. Use $P_j=2^j j!$. For $a\ge2j$ the product formula gives $a^j\le P_j\binom aj$. Write $w_t=(k-1)t$ and
\[
 C_t=\binom{\binom{w_t}k}{t} P_k^t P_t,\qquad K=\sum_{t=2}^s C_t.
\]
If $2k\le n$, $2s\le A$ and $\max(n,s)\le N\le A$, then
\begin{equation}\label{eight}
 \E Z\le K(N/n)^s .
\end{equation}
Indeed, use the upper estimate in \eqref{sand} and
$\binom{A-t}{N-t}/\binom AN=\binom Nt/\binom At$. Bounding the two numerator choices $\binom n{w_t}$ and $\binom Nt$ by $n^{w_t}$ and $N^t$ yields $\E Z_t\le C_t(N/n)^t$. This recovers the order of \cite[equation (8)]{EH}.

\begin{theorem}\label{exist}
For integers $k\ge3$, $s\ge1$, set $J=(k+1)(s+1)+1$. For every sufficiently large $n$ there is an $s$-circuitless $k$-uniform system on $n$ vertices in which each independent set has at most $n^{1-1/(2J)}$ vertices.
\end{theorem}

\begin{proof}
Put $R=\binom{(k-1)s}k$ and take the integers
\[
 q=\lfloor n^{1/J}\rfloor,\quad m=\lfloor n/q\rfloor+1,\quad
 \ell=P_k q^k,\quad L=1+\ell q,\quad N=nL.
\]
It suffices to have $q\ge Q_0$, where
\begin{align*}
 Q_0={}&2+2k+s+(k-1)s+2(Jk+1)+4\cdot 2^{Jk}P_{Jk+1}\\
       &+2P_k(1+P_k)+2RK(1+P_k)^s .
\end{align*}
We record the estimates used below. First $q^2\le n$, $2k\le q\le m\le n$, and $L\le (1+P_k)q^{k+1}$. Thus $2P_kL\le q^{k+2}\le n$, so $2N\le n^2/P_k\le A$. Also $2RKL^s<q^{(k+1)s+1}\le n$. Finally
\[
 4n^k\le4\cdot2^{Jk}q^{Jk}
 \le q^{Jk+1}/P_{Jk+1}\le \binom q{Jk+1}\le2^q.
\]
These estimates hold for every $n\ge Q_0^J$.

Fix an $m$-set $X$, and put $D=\binom mk$ and $u=N-n=\ell qn$. We have $A\le n^k\le(mq)^k\le\ell D$. If $X$ contains fewer than $n$ chosen edges, then at least $u$ of the $N$ choices avoid the family of $D$ internal edges. The number of such samples is at most $\binom{A-D}u\binom An$. The product formula and $u\le N\le A/2$ give
\[
 \frac{\binom{A-D}u}{\binom AN}\le
 \frac{\binom{A-D}u}{\binom Au}
 \le (1-D/A)^u \le 2^{-qn}.
\]
The middle bound is automatic if $u>A-D$. For the last step, $(1-x)^\ell(1+\ell x)\le1$ on $[0,1]$, by induction, and $\ell D/A\ge1$. Summing over the $m$-sets bounds the probability of any such failure by
\[
 \binom nm\binom An\,2^{-qn}
 \le 2^n n^{kn}2^{-qn}\le2^{-n}\le\tfrac12 .
\]

Delete every chosen edge contained in any set counted by $Z$. At most $RZ$ edges are removed. By \eqref{eight} the expected number of deletions is at most $RKL^s<n/2$, so the probability of deleting at least $n$ edges is strictly less than $1/2$. Some sample therefore leaves an edge in every $m$-set. Any violation of \eqref{sparse} in the remainder would have $2\le t\le s$ edges on at most $w_t$ vertices. Extend their union to a $w_t$-set, possible since $w_t\le n$. It was counted by $Z_t$, so all these edges were deleted.

Every independent set now has size at most $\lfloor n/q\rfloor$. Since $n<(q+1)^J\le q^{2J}$, this gives the assertion.
\end{proof}

\subsection*{Scope of the corrections}

The correction by Erd\H{o}s, Hajnal and Rothschild \cite{EHR} concerns Theorem 12.1 on infinite systems. We found no earlier explicit discussion of the three steps considered here. The Moore bound, the finite geometries and the quaternion method are classical. The exponent in Theorem~\ref{exist} is chosen for a direct proof.

There are two distinct issues with the argument on p.~98. Passing to an induced subsystem removes the obstruction from low-degree vertices, but it does nothing to separate branches that meet after leaving the root. Even a regular graph with the full fan at every vertex can have such collisions. In the counting argument on p.~97, the point of taking $s=2$ is that no excess from any other summand can offset the deficit.

\newpage
\section{Formal verification}
The \href{https://doi.org/10.5281/zenodo.25736479}{companion archive} contains the Lean~4.28.0 source, a build script and an axiom audit for all 116 theorems. \leanarchive{} In the following table the namespace is \texttt{EH}. The predicate \texttt{High} with argument $d$ means $\col>d$. Expectations are checked as counts after multiplication by $\binom AN$. The logarithmic and fractional-power statements are expressed by integer inequalities. In particular, the floor in Theorem~\ref{fail} is specified by $5^{4r}\le n^5<5^{4(r+1)}$, and the final independent-set bound by $|Y|^{2J}\le n^{2J-1}$.

The infinite-family proof constructs the matchings and proves the closed-walk bound. For each integer $B\ge1$, the final declaration supplies a system of size $n>B$ with $5^{r-1}>Bn$. The existence proof counts samples directly and covers every $n$ above the stated threshold.

For $p=19$, \texttt{Ham.fixedFailure} proves the entire counterexample without hypotheses. It constructs a single $6$-regular graph of order $13{,}680$, proves \eqref{sparse} through nine edges and exhibits a ten-cycle in that graph. It also checks the fan condition and both inequalities defining $r=7$, then proves $13{,}680<5^6$.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{fail}, finite cases & \texttt{squareFacts}, \texttt{squareQuasi}, \texttt{duadFacts}\\
Proposition~\ref{core} & \texttt{failureOfFan}, \texttt{peel}, \texttt{core}\\
Lemma~\ref{growth} and Proposition~\ref{colour} & \texttt{fork}, \texttt{correctedGrowth}, \texttt{colour}, \texttt{thm136}\\
Theorem~\ref{fail}, infinite family & \texttt{Ham.girth}, \texttt{Ham.forest}, \texttt{Ham.infiniteFailures}\\
Section~3, $p=19$ & \texttt{Ham.girth19}, \texttt{Ham.linkedCycle}, \texttt{Ham.fixedFailure}\\
Theorem~\ref{count} & \texttt{sandwich}, \texttt{actualCounterexample}, \texttt{scaleSeven}\\
Equations \eqref{sand}--\eqref{eight} & \texttt{exactLower}, \texttt{correctSeven}, \texttt{unboundedRatio}, \texttt{correctEight}\\
Theorem~\ref{exist} & \texttt{tailBound}, \texttt{alteration}, \texttt{parameters}, \texttt{thm133}\\
\bottomrule
\end{tabular}
\end{center}

Lean checks the mathematics. Source attribution and priority depend on the historical record.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}